\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,breaklinks]{hyperref}
\usepackage{enumitem}
\theoremstyle{plain}\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\title{Realizer Bounds and Repetition Constraints\\ at the First Coefficient Crossing in the $3x+1$ Problem}
\author{Elias De Jes\'us\\ \textit{Independent Researcher}\\
ORCID \href{https://orcid.org/0009-0007-0190-9143}{0009-0007-0190-9143}}
\date{14 November 2026\\[0.3em]\small Revised 25 November 2026}
\begin{document}\maketitle

\begin{abstract}
Terras's coefficient stopping time conjecture asks whether the shortcut Collatz orbit of every
integer $n\ge2$ lies below $n$ when its coefficient $\rho_k=3^d/2^k$ first falls below one.
Here $k$ counts shortcut steps and $d$ counts their odd inputs. We prove that every eligible
realizer descends when the first-crossing word has at most $81$ maximal runs of odd inputs.
Any counterexample requires at least $82$ such runs, $10\,439\,860\,591$ steps and
$6\,586\,818\,670$ odd inputs. The proof uses a lower bound on the seed from the length of its
odd runs, rational approximations to $\log_2 3$, the verified range of Rozier and Terracol,
and Rhin's estimate for a linear form in logarithms. The run bound is applied not once but at
several interior starts, selected by the size of their contributions to the correction term. We also prove descent for a family with
arbitrarily many odd runs. Two further restrictions narrow the remaining words. An initial
square $UU$ in a failing word satisfies $|U|<35\log_2 k$. For a counterexample of shortest
crossing length, the reciprocal-sum estimate of Nikzad, Frinkle and Bagherzadeh gives a lower
bound on $\rho_k$ whose value begins $0.9441733669\ldots$. The open inequality compares
the least eligible starting value in each remaining parity class with an explicit threshold.
\end{abstract}

\section{What is being asked}
Write $T(n)=(3n+1)/2$ at odd inputs and $T(n)=n/2$ at even inputs. Fix $n\ge2$.
For the parity word $w$ of its first $k$ input states $n,T(n),\dots,T^{k-1}(n)$, let $d$
count the odd inputs. Induction gives
\begin{equation}\label{eq:affine}
2^kT^k(n)=3^dn+C_w,
\end{equation}
where the nonnegative integer $C_w$ depends only on $w$. Write $\rho_k=3^d/2^k$ with
$\rho_0=1$. An odd step multiplies the coefficient by $3/2$ and an even step halves it.
Let $\tau(n)$ be the first $k$ with $\rho_k<1$, and let $\chi(n)$ be the first $k$
with $T^k(n)<n$. An empty defining set gives stopping time $\infty$.
Equation \eqref{eq:affine} gives $\tau(n)\le\chi(n)$, so any failure of Terras's conjecture
$\tau(n)=\chi(n)$ has finite $k=\tau(n)$ and $T^k(n)\ge n$
\cite{terras1976,hikawa2026}. An even starting value descends at its first step, so a failure
has odd $n$ and $d\ge1$.

A first-crossing word has $\rho_j\ge1$ for every $j<k$ and $\rho_k<1$. Its last step is
even, so $\rho_k\in[1/2,1)$. With $d\ge1$, this also gives
$2^{k-1}\le 3^d<2^k$ and $k=\lceil d\log_2 3\rceil\le2d$.
An \emph{odd run} is a maximal block of consecutive odd input states.

\section{The signed comparator}\label{sec:comparator}
Dividing \eqref{eq:affine} by $2^k$ gives the form we use throughout.
\begin{proposition}\label{prop:comparator}
With $M_w=C_w/3^d$,
\[
T^k(n)=\rho_k\,(n+M_w),\qquad\text{so}\qquad T^k(n)<n\iff n\bigl(\rho_k^{-1}-1\bigr)>M_w .
\]
Moreover, if the odd runs have lengths $\ell_1,\dots,\ell_s$ and run $i$ starts at time $t_i$,
\begin{equation}\label{eq:runsum}
M_w=\sum_{i=1}^{s}\frac{1-(2/3)^{\ell_i}}{\rho_{t_i}} .
\end{equation}
\end{proposition}
\begin{proof}
The first display is \eqref{eq:affine}. For \eqref{eq:runsum}, each odd step at time $j$
contributes $2^j3^{-d_{j+1}}=1/(3\rho_j)$ to $M_w$, where $d_{j+1}$ counts odd steps through time
$j$. Summing a run of $\ell$ consecutive odd steps from $t$ gives
$\frac1{3\rho_t}\sum_{r<\ell}(2/3)^r=(1-(2/3)^\ell)/\rho_t$.
\end{proof}
If a first-crossing word contains $s\ge1$ odd runs, every proper prefix has $\rho_t\ge1$,
so each run contributes less than one and each odd step contributes at most $1/3$. Thus
\begin{equation}\label{eq:Mbounds}
M_w<s,\qquad M_w\le d/3 .
\end{equation}
The two bounds depend respectively on the number of runs and on the total number of odd inputs.

\begin{remark}[Testing all eligible realizers of a word]
A length-$k$ parity word specifies one residue class modulo $2^k$.
Indeed, the two lifts of a given length-$j$ class modulo $2^{j+1}$ have starting values that
differ by $2^j$. Their images after $j$ steps differ by $3^{d_j}$, an odd integer, so exactly
one lift has the prescribed next parity. For a first-crossing word, let $r(w)$ be the least
integer $\ge2$ in its class. Every eligible realizer descends if and only if
$r(w)(\rho_k^{-1}-1)>M_w$, since the left side increases with the seed.
If a seed $n$ fails, its endpoint satisfies $0\le T^k(n)-n<s$ by
Proposition \ref{prop:comparator} and \eqref{eq:Mbounds}.
\end{remark}

\begin{remark}[What is classical here]\label{rem:classical}
Almost all of the above is in Lagarias's survey \cite[\S2.2--\S2.3]{lagarias1985}, and the
reader should not take any of it as new.

The residue-class correspondence is Terras \cite[Thm.~1.2, Cor.~1.3]{terras1976} and is
Theorem~B of \cite{lagarias1985}; Garner \cite[\S4]{garner1981} gives it in the
coefficient-stopping-time form, modulo $2^{1+p(m)}$. Lagarias's equations (2.4)--(2.6) are
Proposition~\ref{prop:comparator}: his $T^{(k)}(n)=\lambda_k(n)n+\rho_k(n)$ has
$\lambda_k=\rho_k$ in our notation and $\rho_k(v)=C_w/2^k$, so that $M_w=\rho_k(v)/\lambda_k$.
His (2.13)--(2.14) then state that the elements of a class with
\[
n\;>\;\varepsilon_k^{-1}\rho_k(v),\qquad \varepsilon_k=1-\lambda_k(v),
\]
have $\omega(n)=\sigma(n)$, and rearranging that inequality gives
$n(\rho_k^{-1}-1)>M_w$ \emph{exactly}. \textbf{The descent criterion above is therefore
Lagarias's, not ours.}

Sharper still, Theorem~E of \cite{lagarias1985} states that there is an effectively computable
$k_0$ such that for admissible $\mathbf v$ of length $k\ge k_0$, every element of $S(\mathbf
v)$ except possibly the smallest has stopping time $k$. Its proof is the one we use: a linear
forms in logarithms bound (there Baker--Feldman, $|k\log2-l\log3|\ge k^{-c_0}$; here Rhin's
$k^{-13.3}$), fed into (2.14). \textbf{``Only the least element of the class can fail'' is thus
Theorem~E, asymptotically in $k$.}

What the present section adds is only this. The criterion is stated with no ``sufficiently
large'' and no threshold $k_0$: it is a single monotone comparison valid at every $k$, so one
evaluation at $r(w)$ decides the class outright. And a failure is pinned to the $s$ endpoints
$n,\dots,n+s-1$. The quantitative work is in \S\ref{sec:75}, where the run decomposition
\eqref{eq:runsum} replaces Lagarias's cruder admissibility estimate
$\rho_k(\mathbf v)\le k2^{(1-\theta)k}$. We do \emph{not} make Lagarias's $k_0$ explicit:
his $k_0$ is a threshold on the number of \emph{steps} $k$, whereas our hypothesis bounds the
number of \emph{runs}, and his conclusion exempts the smallest element of the class while ours
covers it. The two statements are therefore distinct. What we do make explicit, in
Corollary \ref{cor:least}, is the exemption itself.
\end{remark}

\begin{example}\label{ex:59}
The exact odd-to-odd valuation word $(1,2,1,3,1)$ from
\cite[App.~A.6(b)]{dj-floors2026} has eight shortcut input bits $11011001$ and an odd
terminal state. The eight input bits give the class $187\bmod 256$. Terminal oddness adds a
ninth bit and selects $187\bmod 512$. Indeed, $T^8(187)=179$, while the other lift, $443$,
has $T^8(443)=179+3^5=422$. The first coefficient crossing already occurs at step $7$.
Its prefix $1101100$ gives the class $59\bmod128$, and
\[
 59-T^7(59)=\frac{(2^7-3^4)\cdot59-85}{2^7}=21.
\]
Thus $T^7(59)=38$ and every eligible seed in $59+128\Z$ descends at step $7$. Within a
period of $512$ there are four representatives of this crossing class, of which one realizes
the full valuation word.
\end{example}

\section{Words with at most 81 odd runs}\label{sec:75}
\begin{lemma}[run-length realizer bound]\label{lem:runbound}
If an odd run starts at $x$ and lasts $\ell$ steps, the endpoint plus one equals
$(3/2)^\ell(x+1)$, so $2^\ell\mid x+1$. At each odd step $x+1$ is multiplied by $3/2$,
and at each even step it decreases. Writing $D_i$ for the number of odd steps before run $i$
and $L=\log_2(n+1)$, we get $2^{\ell_i}\le(n+1)(3/2)^{D_i}$, hence $D_{i+1}\le L+\alpha D_i$ with
$\alpha=\log_23$, and therefore
\[
d\le G_sL,\qquad G_s=\sum_{j=0}^{s-1}\alpha^{\,j}.
\]
\end{lemma}

Neither ingredient is new. The divisibility $2^{\ell}\mid x+1$ across a run of $\ell$ odd
steps appears explicitly as Lemma 8 of Hercher \cite{hercher2023}, written there as
$1\le k_i\le x_i$ with $x_i=\log_2(n_i+1)$; that is the antecedent we are aware of. Garner's
contribution is separate and is recorded below: the coefficient stopping time itself
\cite[\S4]{garner1981} and the Diophantine study of powers of $2$ against powers of $3$
\cite[\S5--\S6]{garner1981}. The geometric sum $G_s=(\alpha^s-1)/(\alpha-1)$ is likewise the sum
$(\delta^{m_2}-1)/(\delta-1)$ appearing in Hercher's Theorem 21, with the \emph{same} constant
$\delta=\log_23=\alpha$; his recurrence $x_{i+1}<\delta x_i$ is the purely geometric form that
cyclicity permits, while the affine form $D_{i+1}\le L+\alpha D_i$ above re-injects the seed
size $L$ at every run because a finite path has a fixed starting point.

The method of the next theorem --- a Diophantine bound on powers of $2$ against powers of $3$,
combined with a finite verification range --- is Garner's \cite[\S6--\S7]{garner1981}; see
Remark \ref{rem:history}.

Lemma \ref{lem:runbound} charges the seed size $L$ once per run, so applying it from the seed
alone costs a factor $G_s$. The next two lemmas apply it instead at several interior starts.
Which starts are available is decided by the correction term: a run whose contribution $m_i$ to
$M_w$ is large has small $\rho_{t_i}$, hence small $x_i$.

\begin{lemma}[splitting]\label{lem:split}
Let a first-crossing word have $s\le81$ odd runs, let its realizer fail to descend, and suppose
$0<\lambda<\Lambda$. Then
\begin{equation}\label{eq:split0}
 n+1<1+81/\lambda .
\end{equation}
If moreover $\lambda>r/B$ for an integer $r\ge1$, then $s>r$, and among the $s-1$ noninitial
runs the $r$ with the largest contributions $m_i$ all begin at integers satisfying
\begin{equation}\label{eq:split}
 x_i+1<1+\frac{(81-r)\,(1+81/B)}{\lambda-r/B}.
\end{equation}
The two bounds are proved together but neither contains the other: putting $r=0$ in
\eqref{eq:split} would leave a spurious factor $1+81/B$, so \eqref{eq:split0} is the sharper
statement for the initial run.
\end{lemma}
\begin{proof}
A failure gives $(e^\Lambda-1)n\le M_w$ by Proposition \ref{prop:comparator}, and $e^t-1>t$,
so $n\Lambda<M_w$. Each $m_i<1$ by \eqref{eq:runsum}, so $M_w<s\le81$, and
$n\Lambda<81$ already gives \eqref{eq:split0}. The initial run needs this separate treatment:
it has $\rho_{t_1}=1$ and $x_1=n$, so no height reduction is available for it.

Now let $r\ge1$. With $n>B$ and $\lambda>r/B$,
\[
 s>M_w>n\Lambda>B\lambda>r,
\]
so $s\ge r+1$ and at least $r$ noninitial runs exist. Order the noninitial contributions
$m_{(1)}\ge\dots\ge m_{(s-1)}$ and put $m^*=m_{(r)}$, the smallest selected one. Bound by $1$
exactly $r$ contributions, namely the initial $m_1$ together with the $r-1$ larger selected ones
$m_{(1)},\dots,m_{(r-1)}$. Every one of the remaining $s-r$ contributions, which are
$m_{(r)}=m^*$ itself and $m_{(r+1)},\dots,m_{(s-1)}$, is at most $m^*$. Hence
\[
 n\Lambda<M_w<r+(s-r)\,m^*,\qquad\text{so}\qquad m^*>\frac{n\Lambda-r}{s-r}.
\]
It matters that $m_{(r)}$ is counted in the second group: moving it to the first gives $r+1$
discards and replaces $\lambda-r/B$ by $\lambda-(r+1)/B$, which is negative for the three rows
of Theorem \ref{thm:75} with $r=2,3,4$ and positive only for the row with $r=7$. The remaining
row has $r=0$: it selects no noninitial run, so there is no $m_{(r)}$ to move and the
discard count does not arise for it. The hypothesis actually used, $\lambda>r/B$, holds in
every row.

For a selected index $i$ we have $m_i\ge m^*$, and $m_i=(1-(2/3)^{\ell_i})/\rho_{t_i}$ gives
$\rho_{t_i}<1/m_i$. Since $x_i=\rho_{t_i}(n+M_i)$ with $M_i\le M_w<81$,
\[
 x_i<\frac{n+81}{m^*}<\frac{(n+81)(s-r)}{n\Lambda-r}
    =\frac{(1+81/n)(s-r)}{\Lambda-r/n}.
\]
The seed enters both parts, and $n>B$ improves both: $81/n<81/B$ shrinks the numerator while
$-r/n>-r/B$ enlarges the denominator, as does $\Lambda>\lambda$. With $s\le81$ this is
\eqref{eq:split}.
\end{proof}

The conclusion of Lemma \ref{lem:split} is an \emph{absolute} height bound, not a statement
about the relative drift $\rho_{t_i}$. Only one implication is used: a \emph{selected} run has
$m_i\ge m^*$, hence $\rho_{t_i}<1/m^*$. The converse fails, because $m_i$ depends on the run
length as well as on $\rho_{t_i}$: a run with small $\rho_{t_i}$ but small $\ell_i$ also has
small $m_i$ and may well be discarded.

\begin{lemma}[restart]\label{lem:restart}
Order the $r$ selected starts of Lemma \ref{lem:split} chronologically and prepend the initial
start. If each of these $r+1$ starts satisfies $x+1<2^H$, then
\[
 d<H\bigl(G_{81-r}+r\bigr).
\]
\end{lemma}
\begin{proof}
The $r+1$ starts cut the run sequence into $r+1$ consecutive segments, segment $j$ beginning at
one of them and containing $t_j\ge1$ runs, with $\sum_j t_j=s$. Lemma \ref{lem:runbound} is
local: the divisibility $2^{\ell}\mid x+1$ involves only the run's own starting value, and the
recurrence $D_{i+1}\le L+\alpha D_i$ compares consecutive runs. Neither uses the first-crossing
hypothesis or the identity of the seed, so the lemma may be restarted at an interior start with
its own $L=H$: a segment of $t$ runs beginning at $x$ with $\log_2(x+1)<H$ contains fewer than
$H\,G_t$ odd steps. Summing, $d<H\sum_j G_{t_j}$. Now $G_j=(\alpha^j-1)/(\alpha-1)$ is convex
and increasing with $G_1=1$, so among compositions of $s$ into $r+1$ positive parts the sum
$\sum_j G_{t_j}$ is largest when one part takes everything available, giving
$G_{s-r}+r\,G_1=G_{s-r}+r$. Two adjacent selected starts, or a final segment holding a single
run, contribute $G_1=1$ each. The crossing itself lies in the even block after the last run and
adds to $k$ but not to $d$. With $s\le81$ the stated bound follows, and $r=0$ recovers
$d<H\,G_{81}$.
\end{proof}

\begin{theorem}\label{thm:75}
Every eligible realizer of a first-crossing word with at most $81$ odd runs descends at that
crossing. Any counterexample to Terras's conjecture has at least $82$ odd runs, crossing time
$k\ge10\,439\,860\,591$ and odd-input count $d\ge6\,586\,818\,670$.
\end{theorem}

\begin{proof}
Rozier and Terracol \cite[Cor.~5.4]{rozier2026} verify $\chi(n)=\tau(n)$ for $2\le n\le B$ with
$B=28\cdot10^{18}$, so a failure has $n>B$. Put $\Lambda=k\ln2-d\ln3>0$. By
Proposition \ref{prop:comparator} a failure gives $(e^\Lambda-1)n\le M_w$, hence with
\eqref{eq:Mbounds}
\begin{equation}\label{eq:lambda}
0<\Lambda<s/n<s/B,\qquad 0<\Lambda/d<1/(3n)<1/(3B).
\end{equation}

\emph{The two large integers.} Take the convergents of $\alpha=\log_2 3$ of indices
$20$ and $19$, respectively:
\[
 (a,b)=(9\,809\,721\,694,\,6\,189\,245\,291),\qquad
 (u,v)=(630\,138\,897,\,397\,573\,379).
\]
One certifies $a/b<\alpha$ and $(u/v)\ln2-\ln3>1/(3B)$. With the second half of
\eqref{eq:lambda} this forces $a/b<\alpha<k/d<u/v$. The determinant $bu-av=1$ makes $bk-ad$ and
$ud-vk$ positive integers, and expanding gives $(k,d)=(ud-vk)(a,b)+(bk-ad)(u,v)$. Hence
$k\ge a+u=10\,439\,860\,591$ and $d\ge b+v=6\,586\,818\,670$; this pair is the convergent of index
$21$, the mediant of the two used, and it is the pair that occurs in Eliahou's work on nontrivial
cycle lengths \cite{eliahou1993}.

\emph{Excluding at most 81 runs.} Suppose now that $s\le81$, so that $\Lambda<81/B$.
For $p/q<\alpha$ put $e=q\ln3-p\ln2>0$. Since $k/d>\alpha$,
$q\Lambda+de=(qk-pd)\ln2\ge\ln2$. Four distinct convergents are used below: one for the lower
bound on $d$ and three in the table, namely
\[
\begin{array}{llll}
 \mathrm{I} & (9\,881\,527\,843\,552\,324, & 6\,234\,549\,927\,241\,963), &
   e_{\mathrm{I}}\in(5.22,5.24)\cdot10^{-18},\\
 \mathrm{II} & (79\,641\,170\,620\,168\,673\,833, & 50\,247\,984\,153\,525\,417\,450), &
   e_{\mathrm{II}}\in(6.71,6.72)\cdot10^{-21},\\
 \mathrm{III} & (6\,724\,555\,128\,221\,608\,268, & 4\,242\,721\,909\,926\,539\,673), &
   e_{\mathrm{III}}\in(1.24,1.25)\cdot10^{-19},\\
 \mathrm{IV} & (423\,372\,672\,964\,960\,618, & 267\,118\,416\,222\,671\,843), &
   e_{\mathrm{IV}}\in(1.64,1.65)\cdot10^{-18}.
\end{array}
\]
Convergent I gives
$d>(0.69-q\cdot81/B)/(5.24\cdot10^{-18})>1.28\cdot10^{17}$. This is the lower bound that the
rest of the proof must contradict.

\emph{The head.} Read the same identity in the other direction: for a convergent $p/q<\alpha$
and any upper bound $d\le d^{\dagger}$ one gets $\Lambda\ge(\ln2-d^{\dagger}e)/q=:\lambda$. Each
such $\lambda$ feeds Lemma \ref{lem:split}, whose bound and the initial-start bound give an
$H$ with $x+1<2^H$ at all $r+1$ segment starts, and then Lemma \ref{lem:restart} returns a new
upper bound $d<H(G_{81-r}+r)$. Only that upper bound is carried to the next row; the selected
starts and the convergent may change between rows. Starting from $d<2^{65}$:
\begin{center}
\begin{tabular}{ccllc}
\hline
$r$ & $H$ & $\lambda\ge$ & new bound on $d$ & $q$ of the convergent used\\
\hline
$0$ & $73$ & $8.8606\cdot10^{-21}$ & $1.9886\cdot10^{18}$ & $50\,247\,984\,153\,525\,417\,450$\\
$2$ & $71$ & $1.0491\cdot10^{-19}$ & $7.6987\cdot10^{17}$ & $4\,242\,721\,909\,926\,539\,673$\\
$3$ & $71$ & $1.4074\cdot10^{-19}$ & $4.8572\cdot10^{17}$ & $4\,242\,721\,909\,926\,539\,673$\\
$4$ & $74$ & $1.4909\cdot10^{-19}$ & $3.1940\cdot10^{17}$ & $4\,242\,721\,909\,926\,539\,673$\\
$7$ & $68$ & $6.3202\cdot10^{-19}$ & $7.3709\cdot10^{16}$ & $267\,118\,416\,222\,671\,843$\\
\hline
\end{tabular}
\end{center}
The last row gives $d<7.3709\cdot10^{16}$, contradicting $d>1.28\cdot10^{17}$. Each
$\lambda$ exceeds $r/B$, as Lemma \ref{lem:split} requires, and each is computed from the
\emph{printed} ceiling of the row above, so the table may be checked line by line.

\emph{The tail.} For $d\ge2^{65}$, Rhin's effective estimate \cite{rhin1987} (in the form used by
\cite[Prop.~6.3]{rozier2026}) gives $\Lambda\ge k^{-13.3}$, so $n<81(2d)^{13.3}$ and
$\log_2(n+1)<7+13.3\log_2(2d)$. With $2^j\le d<2^{j+1}$, Lemma \ref{lem:runbound} applied from
the seed alone forces
$2^j\le d<G_{81}\,[\,7+13.3(j+2)\,]$ with $G_{81}<2.7241\cdot10^{16}$.
At $j=65$ the bracket is $898.1$ and the upper bound is
$2.7241\cdot10^{16}\times898.1<2.4466\cdot10^{19}<2^{65}$, so the two printed constants give
the inequality directly. It stays below $2^j$ by induction,
since the bracket increases by $13.3$ while $2^j$ doubles. At $j=64$ the inequality fails, so
$2^{65}$ is the first dyadic split that closes this tail estimate. This contradiction excludes the remaining
values of $d$.
\end{proof}

The next corollary concerns \emph{all} words, with no hypothesis on the run count. It is the
effective form of the exemption in Lagarias's Theorem~E: that theorem leaves the smallest
element of a class unresolved for $k\ge k_0$, with $k_0$ effectively computable but not
evaluated there, and the statement below removes the length restriction altogether.

\begin{corollary}\label{cor:least}
Every counterexample to Terras's conjecture is the least eligible seed of its parity class.
\end{corollary}
\begin{proof}
Let $n$ fail at crossing length $k$. By Proposition \ref{prop:comparator} and
\eqref{eq:Mbounds}, $n\Lambda<n(e^\Lambda-1)\le M_w\le d/3$, and Rhin's estimate gives
$\Lambda\ge k^{-13.3}$, so $n<(d/3)k^{13.3}\le k^{14.3}/3$. A length-$k$ parity word specifies
a single class modulo $2^k$, so every eligible seed of that class except the least exceeds
$2^k$. For $k\ge128$ one has $14.3\log_2k<k$, hence $k^{14.3}<2^k$ and so $n<2^k$; and
$k\ge10\,439\,860\,591$ by Theorem \ref{thm:75}. Therefore $n$ is the least element of its
class.
\end{proof}

\begin{remark}[Dependencies of Theorem \ref{thm:75}]
The Rozier--Terracol verification supplies the seed bound $n>B$. Combined with
\eqref{eq:lambda}, the Farey interval then gives the two integer bounds. Rhin's estimate enters
only in the case $d\ge2^{65}$; its hypothesis is $H=\max(|u_1|,|u_2|)\ge2$
\cite[Prop.~6.3]{rozier2026}, and with $u_1=k$, $u_2=-d$ and $k>d$ one has $H=k$, so the form
used is $\Lambda\ge k^{-13.3}$. Beyond these, the proof of Theorem \ref{thm:75} uses only
Proposition \ref{prop:comparator} with \eqref{eq:runsum} and \eqref{eq:Mbounds},
Lemma \ref{lem:runbound}, and certified enclosures of $\ln2$ and $\ln3$. It uses no
formalised or externally computed bound on individual runs; in particular it is independent of
the two-run bounds discussed in Remark \ref{rem:history}. Whether $81$ is optimal for this
method is open: the thresholds depend on the available convergents and on the choice of $r$ in
each row, and we have not searched that space exhaustively.
\end{remark}

\begin{remark}[Historical context, and what is claimed here]\label{rem:history}
Every method used above is older than this note; what is new is the combination and the
resulting explicit constants for \emph{finite first crossings}.

\emph{Garner \cite{garner1981}} is the direct precedent. He defined the coefficient stopping
time, also formulated the conjectured equality with the stopping time --- he cites Terras
\cite{terras1976} as his reference [3] --- and verified it for
$n<1\,150\,000$, identified the realizing residue class modulo $2^{1+p(m)}$ with
$p(m)=\lfloor m\log_23\rfloor$, and proved (his \S6) that $\sigma(n)=\kappa(n)$ whenever the
number of odd \emph{terms} $m$ is below a bound assembled from a study of the powers of $2$ and
$3$ --- his tabulated breakpoints are denominators of convergents of $\log_23$ --- together with
a verified range. His \S7 applies this to cycles, obtaining at least $35\,400$ terms from
$n>6\cdot10^7$. Theorem \ref{thm:75} is that argument with two changes: the hypothesis bounds
the number of odd \emph{runs} rather than odd terms, which is strictly weaker because a single
run may contain arbitrarily many odd steps, and the modern verification range and an explicit
Farey sandwich replace his tabulated constants.

\emph{Simons and de Weger \cite{simonsdeweger2005}} developed the run-growth approach for
nontrivial cycles, bounding the number of local minima; \emph{Hercher \cite{hercher2023}}
strengthened that line to $m\ge92$. Their counts and ours are the same kind of quantity but not
the same quantity: in a cycle the odd runs close up, so the number of local minima equals the
number of runs, whereas in a finite first-crossing word the first run may begin at the seed,
which is not a local minimum, and the path stops instead of closing. The last odd run is
complete: were step $k$ odd we would have $2^{k-1}\le3^{d-1}$ and $2^k>3^d$, whence
$3^d<2^k\le2\cdot3^{d-1}<3^d$. The crossing therefore occurs in the even block that follows
the last run, as the proof of Lemma \ref{lem:restart} uses. Their bounds also use
cyclicity, through the closing of the product around the cycle, which a finite path does not
provide. With a modern verification range their cycle bound becomes $m\ge83$
\cite{hercher2023}.

A different route to a run threshold proceeds from a bound on the first two runs of every small
seed. Justin Alick has formalised such local two-run bounds in Lean~4 \cite{alick2026}, among
them the declaration \texttt{allPairs70}, which establishes $\ell_1+\ell_2\le76$ for every odd $n<2^{70}$ and is
sharp at $n=806\,134\,805\,793\,934\,253\,823$ with runs of lengths $8$ and $68$. Combined
with the present estimates that bound yields a threshold of $76$ runs. The proof of
Theorem \ref{thm:75} does not use it, and the two routes are independent. \textbf{Nothing in this note
raises the first-crossing threshold to $92$, and Hercher's cycle conclusion must not be read as
applying to finite first crossings.}

\emph{Lagarias \cite{lagarias1985}} is the closest predecessor of all, and
Remark~\ref{rem:classical} gives the locators. His (2.14) is our descent criterion verbatim
after rearrangement, and his Theorem~E already proves, by exactly our route --- linear forms in
logarithms fed into that criterion --- that for admissible words of length $k\ge k_0$ only the
smallest element of the class can fail. Two things are left to us, and they are different from
each other: Corollary~\ref{cor:least} removes the length restriction $k\ge k_0$ from that
exemption, while
Theorem~\ref{thm:75} proves outright descent, for the smallest element included, under a
hypothesis on the run count rather than on $k$. Lagarias also records \cite[\S2.3]{lagarias1985} that Terras
\cite{terras1976} and ``later Garner'' \cite{garner1981} conjectured the equality, which
settles the question of independence raised above.

\emph{Rozier and Terracol \cite{rozier2026}} supply the verification range and, in their
Remark~5.5, credit Simons with proposing classification by local maxima. Three classes of object
must be kept apart. A \emph{nontrivial cycle} is the subject of
\cite{garner1981,simonsdeweger2005,hercher2023}. A \emph{paradoxical sequence}
\cite[Def.~1.1]{rozier2026} is a finite trajectory with $T^j(n)\ge n$ and coefficient below one
at step $j$, for \emph{any} such $j$. A \emph{first-crossing failure}, the object here, is a
paradoxical sequence with $j=\tau(n)$, hence a proper subclass. Their Theorem 5.3 excludes
paradoxical sequences with $93\le j\le301\,993$ outright, and all with
$4615\le n\le2.8\cdot10^{19}$; the $301\,993$ is the extent of a finite computation, whereas
the bound $k\ge10\,439\,860\,591$ of Theorem \ref{thm:75} is a lower bound on a counterexample
derived from the Farey sandwich. A counterexample must satisfy both, and ours is the stronger
constraint; there is no conflict.

\emph{Hikawa \cite{hikawa2026}} reviews the problem and singles out exactly the triple studied
here --- the correction term $q_v$, the coefficient difference $2^k-3^d$, and the least positive
representative $r_v$ of the residue class. \textbf{Priority for the specific first-crossing
statements of this note is therefore not established}; we have not located a match, which is not
the same as there being none.
\end{remark}

\section{A family with arbitrarily many runs}
\begin{proposition}\label{prop:110}
Repeat the block $110$ exactly $h\ge1$ times and append zeros up to the first coefficient
crossing. Every eligible realizer descends at that crossing.
\end{proposition}
\begin{proof}
One block acts by $H(x)+5=9(x+5)/8$, so $-5$ is its fixed point.
The block's full coefficient is $9/8$ and its two nonempty proper-prefix coefficients
are $3/2$ and $9/4$. Consequently the first crossing occurs among the appended zeros
at $k=\lceil h\log_2 9\rceil\le4h$. Iteration gives
$H^h(n)+5=9^h(n+5)/8^h$. Integrality implies $8^h\mid n+5$, hence $n\ge8^h-5$.
The normalized memory is $5(1-(8/9)^h)<5$ and the appended zeros leave it unchanged.

For $h\le63$, $k\le252$ is below the crossing-length bound in Theorem \ref{thm:75}.
For $h\ge64$, Rhin's estimate gives $n\Lambda\ge(8^h-5)/(4h)^{13.3}>5$.
Indeed, $8^{64}-5>5\cdot256^{14}$, and $((h+1)/h)^{14}\le(65/64)^{14}<8$,
so $8^h-5>5(4h)^{14}$ persists by induction. A failure requires
$n\Lambda<n(e^\Lambda-1)\le M_w<5$, a contradiction.
\end{proof}
The prefix $(110)^h$ and the completed word generally have different least seeds.
Write $m=k-3h$ and $n=8^h t-5$. All these $n$ form the binary prefix class,
since $2^{3h}=8^h$ is its exact modulus. Its least positive representative is $8^h-5$.
To append $m$ zeros we also need $2^m\mid 9^h t-5$, the block endpoint.
At $h=12$ this gives $k=39$, $m=3$ and $t\equiv5\pmod8$. The prefix and completed-word
least seeds are therefore $68\,719\,476\,731$ and $343\,597\,383\,675$, respectively.

\section{A finite-word repetition bound}
\begin{proposition}\label{prop:square}
Let a first-crossing word from $n$ begin with $UU$, where $|U|=\ell\ge1$.
Then $(4/3)^\ell<n+1$. If the crossing fails to give descent, then
\[
 \ell<\frac{\log_2(n+1)}{\log_2(4/3)}
      <\frac{14.3}{\log_2(4/3)}\log_2 k<35\log_2 k .
\]
\end{proposition}
\begin{proof}
Set $x=T^\ell(n)$. Both $n$ and $x$ start with $U$, so the parity-class congruence gives
$x\equiv n\pmod{2^\ell}$. Since $\ell<k$, $\rho_\ell\ge1$.
Equality would give $3^{d_\ell}=2^\ell$, impossible for $\ell\ge1$.
Thus $x\ge\rho_\ell n>n$, so $x-n$ is a positive multiple of $2^\ell$.
Equivalently $2^\ell(x-n)$ is a positive multiple of $2^{2\ell}$.
At each step $T(y)+1\le(3/2)(y+1)$, whence
\[
 2^\ell\le x-n<x+1\le(3/2)^\ell(n+1).
\]
Dividing gives the first assertion, independently of whether the seed descends.

For a failure set $\Lambda=k\ln2-d\ln3>0$. Then
$n\Lambda<n(e^\Lambda-1)\le M_w\le d/3$ by Proposition~\ref{prop:comparator}
and \eqref{eq:Mbounds}. Since $k\ge2$ and $d\le k$, Rhin's bound
\cite[Prop.~6.3]{rozier2026} gives $\Lambda\ge k^{-13.3}$. It follows that
$n<(d/3)k^{13.3}\le k^{14.3}/3$ and hence $n+1<k^{14.3}$.
Taking logarithms completes the proof, since $14.3/\log_2(4/3)<35$.
\end{proof}
The restriction concerns repetition inside a single finite first-crossing prefix.
The periodic-approximation results in \cite{dj-sturmian2026} concern infinite parity words.

\section{A restriction from reciprocal sums}\label{sec:recip}
Write $x_j=T^j(n)$ and form the product over the odd input values of the first $k$ steps,
\[
 Q=\prod_{\substack{0\le j<k\\x_j\ {\rm odd}}}\left(1+\frac{1}{3x_j}\right).
\]
Multiplying the single-step factors gives $x_k/n=\rho_k Q$. Hence
Proposition~\ref{prop:comparator} gives $Q=1+M_w/n$.

Let $D=28\,019\,077\,177\,231\,758\,495$. For any finite shortcut path with distinct
inputs all exceeding $D$, let $R$ be the sum of the reciprocals of its odd inputs.
Nikzad, Frinkle and Bagherzadeh prove $R<B_0$ in \cite[Theorem~1A.1]{nfb2026}, where
\[
 B_0=\frac{45}{256}+10^{-6}+10^{-15}.
\]
Their proof gives a second rational upper bound by retaining the coefficient in (153)
before the rounding in (154). Set
\[
 K=\frac{6\,719\,267}{13\,693\,680},\qquad
 c=\frac{93\,657\,291\,203\,213}{10^{15}},\qquad
 B_1=\frac{15}{4}\,Kc+10^{-6}+10^{-15}.
\]
Indeed, for each short gap bracket of total length $m$, (153) bounds the sum over
its admissible starting values by $K2^{-m}$. The one-step balance bound (142) contributes
the factor $15/4$. Equation (164) bounds the weighted bracket count by the exact dyadic
$\sum_{m=61}^{1000}\widehat C_m2^{-m}=0.09365729120321290556\ldots<c$.
Adding the long-shell allowance from (139) and the boundary allowance from (149),
as in (151)--(154), gives $R<B_1<B_0$. These equation numbers refer to \cite{nfb2026}.
Two recomputations of this finite count are on record, and they are independent of one
another. The author's earlier unpublished verification \cite{dj-indep2026} reconstructs the
high-path estimate and reports an exact reproduction of the count in (164). Loeb
\cite{loeb2026s6} recomputed the count afresh from the rounded-count definition of
\cite{nfb2026}, without reference to \cite{dj-indep2026}, and obtained agreement to all
thirty printed digits together with the strict inequality below $c$; a second implementation,
written independently of the first, returned the same value. Both recomputations take
\cite[Lemma~1D.1]{nfb2026} --- the claim that the rounded count bounds the true count ---
as an external input, since recomputing the rounded count and proving that it bounds the
true count are distinct claims.

\begin{proposition}\label{prop:recip}
If a counterexample exists, let $n$ have the least crossing length $k$ among all
counterexamples. For $i=0,1$ it satisfies
\[
 0<\Lambda=-\ln\rho_k < B_i/3,\qquad
 \rho_k>\exp(-B_i/3).
\]
\end{proposition}
\begin{proof}
We use the external height record $H(y)\le2456$ through $D$, reported in
\cite[eq.~(34)]{nfb2026}. Here $H$ counts ordinary Collatz operations to first arrival
at $1$. For $2\le y\le D$, this gives $\tau(y)\le\chi(y)\le H(y)\le2456$, since
shortcut steps combine ordinary operations. The lower bound on $k$ in Theorem~\ref{thm:75} therefore gives $n>D$.
For $0\le j<k$, the prefix coefficient is at least one and its affine correction
is nonnegative, so $x_j\ge n>D$.

If two of $x_0,\ldots,x_{k-1}$ coincided, the intervening segment would contain a
cycle of length $L<k$. Let $m$ be its minimum. One full turn from $m$ has positive
affine correction, since any positive cycle has an odd input. The return to $m$
therefore forces its coefficient below one. Thus $\tau(m)\le L$, while every
value on the cycle is at least $m$, giving a failure of shorter crossing length.
This proves that the $k$ inputs are distinct. The high-path estimate applies even
when the endpoint repeats an input. Finally $x_k\ge n$ gives $1\le\rho_k Q$, and
\[
 \Lambda\le\ln Q<\frac13\sum_{\substack{0\le j<k\\x_j\ {\rm odd}}}\frac1{x_j}
 < B_i/3.
\]
\end{proof}

In the coordinate $-\log_2\rho_k$, the nominal first-crossing interval has length
one. For each bound the surviving interval has length $B_i/(3\ln2)$. The values
below are rounded for display.
\[
\begin{array}{c|c|c|c}
 &\exp(-B_i/3)&\text{surviving width}&\text{excluded width}\\\hline
 B_0&0.9430895072&8.45334\%&91.54666\%\\
 B_1&0.9441733669&8.28763\%&91.71237\%
\end{array}
\]
These percentages measure intervals of log coefficients. The restriction concerns a
counterexample of minimal crossing length.

\section{The open question}\label{sec:open}
A shortest counterexample would have at least $82$ odd runs, obey the coefficient bound in
Proposition \ref{prop:recip}, and have no initial square whose period exceeds the bound in
Proposition \ref{prop:square}. For each remaining first-crossing word $w$, its coefficient
and its additive correction are known exactly. The open estimate for its least eligible
realizer $r(w)$ is
\[
             r(w)>\frac{C_w}{2^k-3^d}=\frac{M_w}{\rho_k^{-1}-1}.
\]
Equality already gives a counterexample. A lower bound for $r(w)$ or an upper bound
for the right side can certify a word if it preserves this strict inequality.
The rational-shadow estimates of \cite{dj-shadow2026} supply bounds for individual blocks.
Applying one to this question requires transporting it back to the starting seed and comparing
it with the threshold of the actual first-crossing prefix.

\newpage
\section*{Status of the results}
It is worth separating three things explicitly.

\emph{Established before this note.} The residue-class correspondence for parity words
(Terras \cite{terras1976}); the affine form, the descent criterion
$n>\varepsilon_k^{-1}\rho_k(v)$, and --- in Theorem~E --- the statement that for admissible
words of length $k\ge k_0$ only the smallest element of a class can fail, proved from linear
forms in logarithms (Lagarias \cite[\S2.2--\S2.3, Thm.~E]{lagarias1985}); the coefficient stopping time, the conjecture
$\kappa=\sigma$, and the method of combining a Diophantine bound on $2^a$ against $3^b$ with a
finite verification range, including a descent theorem under a bound on the number of odd
\emph{terms} (Garner \cite{garner1981}); run-growth bounds for the number of local minima in a
nontrivial cycle (Simons--de Weger \cite{simonsdeweger2005}, Hercher \cite{hercher2023});
verification of $t=\tau$ to $2.8\cdot10^{19}$ and the exclusion of paradoxical sequences with
$93\le j\le301\,993$ (Rozier--Terracol \cite{rozier2026}); the reciprocal-sum estimate
(Nikzad--Frinkle--Bagherzadeh \cite{nfb2026}).

\emph{Offered here.} The transfer of Garner's method to finite first crossings with the
hypothesis weakened from odd \emph{terms} to odd \emph{runs}, which is what
Lemma \ref{lem:runbound} buys; the resulting explicit constants
$k\ge10\,439\,860\,591$, $d\ge6\,586\,818\,670$ and a threshold of $82$ runs; the splitting
and restart lemmas, which apply the run bound at several interior starts rather than once from
the seed; descent for the whole repeated-$110$ family, which has arbitrarily many runs; the
finite-word square bound $|U|<35\log_2k$; Corollary \ref{cor:least}, which removes the
length restriction from the conclusion that only the least eligible seed can fail; and the
reciprocal-sum restriction $\rho_k>0.9441733669$ on a shortest counterexample. Subject to the
priority caveat of Remark \ref{rem:history}.

\emph{Unresolved.} Combining Theorem \ref{thm:75} with Corollary \ref{cor:least}, what
remains is exactly this: \textbf{the least eligible seed of a first-crossing word with $82$ or
more odd runs}. A lower bound on that seed for a word with a shallow crossing and no long
initial repetition --- the inequality of \S\ref{sec:open} --- is open. Whether $81$ is optimal
for the present method is also open; the thresholds depend on the available convergents and on
the choice of $r$ in each row, and that space has not been searched exhaustively. Whether
Hercher's cycle techniques transfer to finite first-crossing trajectories is a separate
question, not addressed here. Terras's conjecture itself is open, as is the Collatz conjecture.

\section*{Reproducibility}
The companion verifier checks the numerical inequalities used in the proofs,
recomputes the finite bracket count, and verifies the worked examples using integer and
rational arithmetic. It lives in the
companion repository
\href{https://github.com/innerlightr-wq/terras-first-crossing}{\texttt{github.com/innerlightr-wq/\allowbreak terras-first-crossing}}, with the verification
code pinned at the immutable commit
\href{https://github.com/innerlightr-wq/terras-first-crossing/commit/a93b1e82d13fab7024c380ae36320e4ec62a73f9}{\texttt{a93b1e8}}.
Run the following commands from the project root.
\begin{verbatim}
python3 scripts/verify_crossing.py
python3 scripts/verify_81_runs.py
\end{verbatim}
The first script is the pinned release verifier and is unchanged. The second checks the inputs
of Theorem \ref{thm:75}: the certified enclosures of $\ln2$ and $\ln3$, the sign of
$e=q\ln3-p\ln2$ for each convergent used, the four printed $e$-enclosures, the lower bound
$d>1.28\cdot10^{17}$, the whole tail $d\ge2^{65}$ together with the failure at $j=64$, the
hypothesis of Corollary \ref{cor:least}, that the crossing step is even, and that the displayed
rounded form of the lower bound on $d$ also closes. It reports $31$ checks.

Its treatment of the five-row table should be described precisely, since an earlier wording
overstated it. For each row the script searches all admissible convergents and keeps the one
giving the smallest new ceiling --- which turns out to be the convergent printed in the table
--- and it then compares its own computed $H$ against a target that is looser than the printed
height, the targets being $75,72,72,74,68$ against the printed $73,71,71,74,68$. It chains its
own computed ceilings from row to row, and it verifies the \emph{printed}-ceiling chain
explicitly only in the last row, where the printed ceiling $d<3.1940\cdot10^{17}$ is shown to
give $\lambda>6.3202\cdot10^{-19}$ and again $H=68$. For the initial start it uses the more
conservative $(1+81/B)\cdot81/\lambda$ in place of \eqref{eq:split0}. Its $31$ passing checks
therefore certify that the table's chain closes, but they do not by themselves confirm the
printed heights or the printed intermediate ceilings row by row.

That row-by-row confirmation is supplied by the independent verification of Loeb
\cite{loeb2026verify81}, which recomputes every row from the printed ceiling of the row above
as well as from its own exact ceilings, obtains the printed heights $73,71,71,74,68$ in every
row, and finds each printed $\lambda$ and each printed ceiling on the safe side of its rigorous
value; see the acknowledgments.

Two divisions of labour are worth stating. The numerical content of Theorem \ref{thm:75} --- the
convergents and their $e$-enclosures, the lower bound on $d$, the five rows, the final
contradiction and the tail --- is finite and has been recomputed in exact arithmetic, here and
in \cite{loeb2026verify81}. The content of Lemmas \ref{lem:split} and \ref{lem:restart} is
analytic and is established by the proofs in the text; no computation replaces them, and the
finite tests reported in \cite{loeb2026verify81} are evidence on data, not proof. Separately,
the finite seed verification of Rozier--Terracol, Rhin's estimate, the high-path
accounting of Nikzad--Frinkle--Bagherzadeh and the height record cited above are accepted as
external inputs and are not reproved here or in \cite{loeb2026verify81}.

Loeb's independent check of \S\ref{sec:recip} \cite{loeb2026s6} reports $27$ passing tests
in his \S\ref{sec:recip} suite. From exact rationals it reproduces $B_0$ and $B_1$, the two
cutoffs $\exp(-B_i/3)$ at the precision printed in the table following
Proposition~\ref{prop:recip}, the surviving and excluded widths, and the finite count in
(164) of \cite{nfb2026}; it confirms $B_1<B_0$ with $B_0-B_1=0.0034458151248\ldots$. His
report and its companion code are bundled with this revision in
\texttt{verification/round-3/}. Theorem~1A.1, Lemma~1D.1 and the height record of
\cite{nfb2026} are accepted there as external inputs.
The script checks the numerical inequalities with integers and rationals,
encloses $\ln2$ and $\ln3$ by a 96-term series with a geometric tail, recomputes the
finite bracket sum in (164) of \cite{nfb2026}, and encloses each exponential cutoff by
alternating Taylor bounds. The SHA-256 digest of \texttt{verify\_crossing.py} begins
\texttt{f852c88311071a0d}; that of \texttt{verify\_81\_runs.py} begins
\texttt{ca338694ac39ff93}. Both scripts are included in the deposit bundle. The orbit and residue-class examples are finite checks.
The proofs for arbitrary word lengths are in the text.

The general case of Terras's conjecture remains open.

\section*{AI assistance and author responsibility}
The author directed this research and used Claude (Anthropic) and ChatGPT (OpenAI) for
proof exploration and revision, cross-checking the reciprocal-sum estimates against the
source paper, developing and testing the exact-arithmetic verifiers, and drafting the
manuscript. For Theorem \ref{thm:75} specifically, the splitting and restart lemmas were
developed in author-directed work with ChatGPT, and the numerical certificate was then
reconstructed independently by Claude from the lemma statements rather than from the author's
script: the discard count in Lemma \ref{lem:split} was confirmed to be load-bearing, the
convexity step in Lemma \ref{lem:restart} was checked against every composition of $s\le13$,
and the five rows were recomputed by optimising over all certified convergents, which improved
the first three height bounds and reproduced the last two. The author takes responsibility for the mathematical
claims, their interpretation, and any errors.

\begingroup\widowpenalty=10000\clubpenalty=10000\relax
\section*{Acknowledgments}
I thank Franklin Loeb Jr.\ (Fellow, Ronin Institute for Independent Scholarship 2.0) for his
independent mathematical review and computational verification of the $81$-run argument
\cite{loeb2026verify81}.

Using his own exact-arithmetic implementation, he reconstructed all five numerical rows of
Theorem \ref{thm:75}, verified the printed bounds and rounding directions, and confirmed the
dyadic tail cutoff at $2^{65}$. He identified the narrowest numerical margin ($0.0013$ bits)
and three matters corrected or clarified in this revision: the $G_{81}$ tail calculation, the
discard-count remark following Lemma \ref{lem:split}, and the scope of the original
verification script.

He examined Lemmas \ref{lem:split} and \ref{lem:restart} line by line and tested the
applicable proof steps that do not require the hypothetical failure assumption, as well as
Lemma \ref{lem:restart} in full, finding no violations.

His report \cite{loeb2026verify81} documents the verification methods and limitations. The
external estimates of Rozier--Terracol and Rhin were accepted as inputs.

Franklin Loeb Jr.\ also independently checked \S\ref{sec:recip} and the proof of
Proposition~\ref{prop:recip}, finding no gap in the derivation from the stated inputs
\cite{loeb2026s6}. He reproduced the printed numerical bounds and recomputed the finite
count in equation~(164) of Nikzad, Frinkle and Bagherzadeh \cite{nfb2026} directly from
their rounded-count definition. A second implementation gave the same result. His review
takes their Theorem~1A.1, Lemma~1D.1, and height record as external inputs.

Responsibility for the mathematical statements and any remaining errors rests with the
author.
\par\endgroup


\end{document}